\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\Ric}{\mathrm{Ric}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\title{Simultaneous minimax recovery of local Ricci-law coefficients from calibrated pp-wave spectra}
\author{Lin Tao\\Independent Researcher, Shanghai, China}
\date{}
\begin{document}
\maketitle
\begin{abstract}
An exact nonlinear pp-wave reduction of a finite local higher-derivative metric action makes its Ricci form factor observable through calibrated positive null-dust densities. For a degree-$K$ response polynomial normalized at zero and constrained in supremum norm on a positive spectral band, we determine the exact deterministic bounded-error minimax risk of each action coefficient and every unconditional monotone coefficient norm. A single $K$-tag menu of weighted Chebyshev alternation points attains all these risks simultaneously, while two fixed physical worlds give the same noisy record even on the full band. The first coefficient remains exponentially ill-conditioned in the degree despite perfect gain calibration. The result concerns the stipulated local classical action and observation contract, not the identification of arbitrary gravitational dynamics.
\end{abstract}

\section{Physical observation contract}
We ask how much of a finite local Ricci correction can be recovered when spectral response measurements are calibrated, not whether a given effective action is dynamically preferred. Consider four-dimensional metric signature $(-+++)$ and the classical action
\begin{equation}
 S_g=\frac1{2\kappa}\int\sqrt{|g|}\,
 [R+RA(\Box)R+R_{ab}B(\Box)R^{ab}]\,d^4x,
 \qquad S_m=-\frac12\int\sqrt{|g|}\rho g^{ab}\partial_a\phi\partial_b\phi\,d^4x .
 \label{act}
\end{equation}
Here $\kappa>0$ is fixed, $A$ is any finite real polynomial, $B$ has degree at most $K-1$ with known $K\ge1$, $\Box=g^{ab}\nabla_a\nabla_b$, and the cosmological term is absent. The density multiplier $\rho$ is nonnegative. All statements are local; no asymptotic-flatness, global energy, perturbative stability, or ghost-freedom assumption is imposed.

Consider the Brinkmann metric
\[
 ds^2=-2du\,dv+H(x)du^2+dx^2+dy^2 .
\]
The null covector $\ell=du$ is parallel, $\ell^a=-\partial_v$, $\det g=-1$, and $\Ric_{ab}=r\ell_a\ell_b$, $r=-H''/2$, with $R=0$. For example the nonzero connection entries are $\Gamma^x_{uu}=-H'/2$, $\Gamma^v_{ux}=\Gamma^v_{xu}=-H'/2$, giving the stated curvature. On a tensor $r(x)\ell\otimes\ell$, $\Box$ acts as $\partial_x^2$ on the coefficient. The metric Euler tensor in this sector is exactly
\begin{equation}
 [1+\Box B(\Box)]\Ric_{ab}=\kappa T_{ab}.
 \label{reduction}
\end{equation}
We use the nonlinear pp-wave reduction of the full Euler tensor in Kilicarslan \cite{kil}, Eqs.~(1),(4),(16), setting the Weyl form factor to zero and absorbing its common prefactor into $A,B$. The mechanism is that curvature and all its derivatives have two null indices: fully contracted scalar products and rank-two products of two curvature factors vanish, while the surviving linear Ricci derivative term is $\Box B(\Box)\Ric$. This is a restriction of the full Euler equation, not a linearized metric or a claim about the source-free solution set. The scalar term $RA(\Box)R$ has zero first variation when $R$ vanishes identically: even the variation of the operator has a vanishing scalar curvature on either side. It is therefore invisible to this whole sector.

Varying $S_m$ imposes $(\nabla\phi)^2=0$ and $\nabla_a(\rho\nabla^a\phi)=0$. Taking $\phi=u$ solves both for every smooth $v$-independent $\rho$; the stress is $T_{ab}=\rho\ell_a\ell_b$. Thus (\ref{reduction}) gives the exact physical equation
\[
 P(\partial_x^2)r=\kappa\rho,\qquad P(z)=1+zB(z).
\]
For each chosen $\lambda>0$, use the calibrated local profile
\begin{equation}
 H=-3x^2+\frac2\lambda\cos(\sqrt\lambda\,x),\qquad
 r=3+\cos(\sqrt\lambda\,x),\qquad
 \rho=\frac{3+p(\lambda)\cos(\sqrt\lambda\,x)}\kappa,
 \quad p(\lambda)=P(-\lambda).
 \label{profile}
\end{equation}
Then $\phi=u,\rho$ and the metric solve all the displayed equations. There is no need for a fictitious signed matter source. A raw density detector with calibrated gain $g_c>0$ and a common unknown additive zero $d$ reads $g_c\rho+d$. Taking the half-difference at cosine phases $+1,-1$ gives exactly $g p(\lambda)$ with $g=g_c/\kappa$. We assume $g$ known exactly. Errors in this normalized scalar are deterministic absolute errors bounded by $\delta$. These are stipulated actual local profiles with known curvature and calibrated readout, not a claim about the physical cost of producing a source or estimating curvature. If raw half-difference measurements each have error $\delta$, the normalized half-difference inherits the same bound.

Fix $I=[L,U]$ with $0<L<U$, $0<\eta<1/2$ and define the symmetric compact prior
\begin{equation}
 \mathcal P_K=\left\{p=1+\sum_{j=1}^Ka_j\lambda^j:\ 
 \norm{p-1}_{I,\infty}\le\eta\right\}.
 \label{prior}
\end{equation}
All these profiles have $\rho\ge(2-\eta)/\kappa>0$. The coefficient of $z^{j-1}$ in $B$ is $(-1)^ja_j$, so absolute coordinate losses coincide. The band prior is not a degree-uniform action coefficient bound. A tag returns
\begin{equation}
 y_i=gp(\lambda_i)+e_i,\qquad |e_i|\le\delta.
 \label{data}
\end{equation}
We allow arbitrary estimates in $\R^K$, not just estimates that satisfy the prior. The exact minimax risks below apply to absolute coordinate error and norms $N$ on $\R^K$ satisfying $N(x)=N(|x|)$ and $N(u)\le N(v)$ whenever $0\le u\le v$ coordinatewise; examples include all positive weighted $\ell^q$ norms. We use fixed coefficient units.

\section{Exact risks and a common optimal design}
Let $V_K=\{v:\deg v\le K,\ v(0)=0\}$. Let $Q_K$ be the monic polynomial of degree $K$ in $V_K$ with minimum uniform norm on $I$, and set
\[
 W_K=Q_K/\norm{Q_K}_{I,\infty},\qquad w_j=[\lambda^j]W_K .
\]
Equivalently, $Q_K=\lambda R_{K-1}$ is the classical weighted monic uniform approximation problem with weight $\lambda$.
\begin{theorem}\label{main}
For every $K\ge1$ and $\delta\ge0$, put $t=\min\{\eta,\delta/g\}$. The minimax risks for coefficient $j$ and for norm $N$ are respectively
\begin{equation}
 \mathcal R_j=t|w_j|,\qquad
 \mathcal R_N=t N(w).
 \label{risk}
\end{equation}
One predetermined menu of $K$ alternating extrema of $W_K$ attains both formulae for all $j$ and $N$ together. The lower bounds hold even if all noisy band values are provided, including private randomized estimates with expected loss. At exact data, at least $K$ nonzero scalar tags are necessary for uniform deterministic recovery of even a specified single coefficient, including adaptive selection, and $K$ distinct positive tags suffice.
\end{theorem}

\begin{lemma}\label{alt}
$Q_K$ exists and is unique. There are increasing $\lambda_1,\ldots,\lambda_K$ in $I$ with
$W_K(\lambda_i)=(-1)^{K-i}$. For $K=1$ one takes $\lambda_1=U$.
\end{lemma}
\begin{proof}
A bounded uniform norm on the finite-dimensional space bounds its coefficients by evaluation at $K$ distinct positive nodes (divide by $\lambda$ before ordinary interpolation). The monic slice is closed, so a minimum exists and is positive. For $K>1$ the extrema attaining the norm are finite because $Q_K$ is nonconstant. If there are fewer than $K$ alternating points, the ordered norm-attaining points have at most $K-1$ consecutive sign blocks. Choose one real root strictly between each consecutive block. The resulting polynomial of degree at most $K-2$, multiplied by $\lambda$ and with suitable overall sign, is a polynomial $h\in V_{K-1}$ with the same strict sign as $Q_K$ at all norm-attaining points. For sufficiently small $\epsilon>0$, subtracting $\epsilon h$ decreases the absolute value in neighborhoods of those extrema, by continuity and strict signs. On their compact complement there is strict uniform slack. Thus $Q_K-\epsilon h$ is monic with smaller norm, an impossibility. We obtain $K$ alternations. The orientation at the last point is positive by the sign of the leading cardinal coefficients in the interpolation formula below (or by the $K-1$ roots between alternating points and the root at zero). For uniqueness, the average of two distinct minimizers is also a minimizer. At each of its $K$ alternating extrema, both summands must have the same value as the average. Their difference has degree at most $K-1$ and vanishes at these $K$ distinct points, hence is zero.
\end{proof}
This argument is the weighted Haar alternation principle; see \cite{cheney} for its classical setting. We include it to make the use of the extremizer and the fixed exterior zero explicit.

At the nodes of Lemma~\ref{alt}, the constrained cardinal polynomials are
\begin{equation}
 l_i(\lambda)=\frac{\lambda}{\lambda_i}
 \prod_{m\ne i}\frac{\lambda-\lambda_m}{\lambda_i-\lambda_m}.
 \label{cardinal}
\end{equation}
For $A_{ji}=[\lambda^j]l_i$, all elementary symmetric sums appearing in the nonzero coefficients have positive magnitude. Since the numerator has sign $(-1)^{K-j}$ for its $j$th coefficient and the denominator has $K-i$ negative factors, we have
\begin{equation}
 \operatorname{sgn}A_{ji}=(-1)^{i-j},\qquad
 |w_j|=\sum_i |A_{ji}|.
 \label{rows}
\end{equation}
In the second equality each $A_{ji}W_K(\lambda_i)$ has the identical sign $(-1)^{K-j}$ for fixed $j$. Consequently for every $v\in V_K$,
\begin{equation}
 |[\lambda^j]v|\le |w_j|\norm v_{I,\infty},
 \qquad N(\operatorname{coeff}v)\le N(w)\norm v_{I,\infty}.
 \label{all}
\end{equation}
The same $W_K$ realizes all these functional bounds, not only a single norm or one signed contrast. Positivity of the nodes is crucial for the common sign pattern.

\begin{proof}[Proof of Theorem~\ref{main}]
If $\delta/g<\eta$, return the coefficients of the unique polynomial of $V_K$ interpolating $y_i/g-1$ at the nodes of Lemma~\ref{alt}. The error polynomial is precisely $\sum_i(e_i/g)l_i$. Equation~(\ref{rows}) bounds each coordinate by $(\delta/g)|w_j|$; monotonicity gives the norm bound. If $\delta/g\ge\eta$, return the zero coefficient vector and use (\ref{all}). These are explicit estimators with $K$ tags.

For lower bounds take the fixed legal pair $p_\pm=1\pm t W_K$. Both are realized by (\ref{profile}), both have the exact same DC response, and
\[
 gp_\pm(\lambda)+e_\pm(\lambda)=g,\qquad
 e_\pm(\lambda)=\mp gtW_K(\lambda)
\]
on the full band, with $|e_\pm|\le\delta$. Thus all records, even adaptively selected with private randomness, may be identical. The two errors are deterministic functions fixed before any random choices. For each shared estimate $\hat a$, the triangle inequality gives
\[
 |\hat a_j-tw_j|+|\hat a_j+tw_j|\ge2t|w_j|,qquad
 N(\hat a-tw)+N(\hat a+tw)\ge2tN(w).
\]
Taking expectations yields the same worst-case lower bounds for randomized estimators. This proves (\ref{risk}).

For the exact count, arbitrary $K$ distinct positive tags determine $v=p-1$ by (\ref{cardinal}) at those nodes. For a deterministic adaptive algorithm with fewer than $K$ tags, run its baseline transcript $p=1$. Take $K-1$ positive roots $r_m$ containing every queried node, allowing repetitions and padding, and put $h(\lambda)=\lambda\prod_{m=1}^{K-1}(\lambda-r_m)$. Every coefficient of $h$ in degrees $1,\ldots,K$ is nonzero. Small fixed positive multiples $1\pm\epsilon h$ are in the prior and have identical baseline transcripts by induction, but differ in all coefficients. For $K=1$ the product is empty. This lower bound concerns deterministic exact recovery; it does not assert a private-random lower for noiseless hypothesis testing.
\end{proof}

\section{Degree conditioning despite exact calibration}
Let $x(\lambda)=(2\lambda-U-L)/(U-L)$, $x_0=x(0)$, and $T_n$ the ordinary Chebyshev polynomial. The following bounds keep the actual band factors.
\begin{theorem}
Writing $A_{K-1}=|T_{K-1}(x_0)|$,
\begin{equation}
 \frac{A_{K-1}}U\le |w_1|\le \frac{A_{K-1}}L .
 \label{first}
\end{equation}
In particular for any fixed positive band,
\[
 A_{K-1}=\cosh((K-1)\theta),\quad
 \theta=\log\frac{\sqrt U+\sqrt L}{\sqrt U-\sqrt L}>0.
\]
The exact minimax risk for the first correction coefficient is therefore exponential in degree at fixed nonsaturated noise scale, and on saturation it equals $\eta|w_1|$ rather than a degree-independent coefficient radius.
\end{theorem}
\begin{proof}
Write $W_K=\lambda S_{K-1}$, so $w_1=S_{K-1}(0)$ and $\norm S_{K-1}\le1/L$. The norm of evaluation at zero for polynomials of degree $K-1$ on $I$ is $A_{K-1}$. Indeed ordinary cardinal weights evaluated at $0<L$ alternate in precisely the signs of the Chebyshev extrema, up to a common sign, so interpolation at those extrema bounds the evaluation by $|T_{K-1}(x_0)|$ times the supremum norm. Equality is realized by the affine Chebyshev polynomial. For degree zero this is immediate. Conversely the trial $v(\lambda)=\lambda T_{K-1}(x(\lambda))/U$ has norm at most one and slope at zero of magnitude $A_{K-1}/U$. The simultaneous extremality (\ref{all}) gives the lower bound. The hyperbolic expression follows from $\cosh\theta=(U+L)/(U-L)$.
\end{proof}
To contrast targets on the same data, at these fixed nodes band reconstruction is certainly stable for each fixed $K$, but its modulus is different from coefficient error. Even a perfect known gain does not supply an observation of the first derivative at the exterior normalization point. The arithmetic explosion in (\ref{first}) is not a claim about physical magnitudes outside the fixed band.

For illustration $K=1$ gives $W_1(\lambda)=\lambda/U$. At $K=2$ let $Q_2=\lambda(\lambda-c)$. If $U/L\le1+\sqrt2$, set $c=(U^2+L^2)/(U+L)$ so that the negative minimum is at $L$ and the positive maximum at $U$. Otherwise set $c=2(\sqrt2-1)U$; the negative minimum is now at the interior vertex $c/2$ and balances the positive maximum at $U$. In each case $E=U^2-cU>0$ is the norm of $Q_2$. The two opposite extrema certify optimality: another monic polynomial differs by a multiple of $\lambda$, which cannot reduce both strict opposite magnitudes, since $\lambda>0$. Thus $|w_1|=c/E$, $|w_2|=1/E$. This explicitly shows that using only band endpoints is not always optimal.

\section{Scope and relation to existing methods}
The physical reduction is due to prior exact pp-wave analysis \cite{kil}; the monic alternation and external Chebyshev evaluation are classical approximation theory \cite{cheney}. Our contribution is the common exact estimation design for all coefficientwise monotone losses, the matching fixed physical pair with positive matter for all noisy band data, and its implication for local Ricci-law conditioning. We distinguish a calibrated response from the underlying complete action: the scalar sector is invisible, and without a degree bound any fixed finite menu admits exact polynomial aliases $P\mapsto P+\epsilon z\prod_i(z+\lambda_i)$, with positivity on the fixed band ensured by taking $\epsilon$ small. The physical law is tested only within the stated family and under known gain and curvature calibration. Unknown gain, general measurement resources, arbitrary signed coefficient contrasts, microscopic matter, other gravitational sectors or nonlocal laws require separate analysis. The mathematical results also do not make claims of experimental instrumentation or of a general derivation of Einstein gravity.

\paragraph{AI assistance.} ChatGPT extensively assisted mathematical research, proof development, drafting and checking under the author's direction. Contact: \texttt{lintao\_mailbox@163.com}; ORCID 0009-0004-1291-515X.

\end{document}